\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{hyp}{Input}
\theoremstyle{remark}\newtheorem*{rem}{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\vp}{\varpi}
\newcommand{\sn}{\sigma}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Ad}{Ad}
\title{A string tension for $SU(2)$ lattice gauge theory\\ on a small twisted two-torus, uniform in the cutoff:\\ a conditional proof}
\author{Reperta Laboratory \and Jehu Lara}
\date{29 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We consider four-dimensional $SU(2)$ lattice gauge theory with the Wilson action on $B\times T$, where $T$ is a small two-torus of side $R$ with 't~Hooft twist $-1$ and $B$ is a large two-torus of side $\ell$. Let $Z_\pm$ be the partition functions of the even and odd electric flux sectors. Let $\mu$ be the inverse coupling at the scale $R/M$, with $M$ a power of $\log\mu$. Along one trajectory of bare couplings we show, for $\mu$ large, for all sufficiently fine cutoffs and for dyadic $\ell\ge\mu^2R$, that $\log(Z_+/Z_-)\ge(\ell/R)^2\exp(-\mu^{1+o(1)})$. At a fixed cutoff such bounds are known: Kiichi, Shiori and Rin proved them for the flux, also by inserting a thick vortex, and Misumi for Wilson loops. What is added here is that the bound does not depend on the cutoff. An area law for rectangular Wilson loops parallel to $B$ follows. The proof inserts one smooth centre vortex and compares two densities. It is \emph{conditional}: it uses the block-spin construction of \cite{oai}, the extension of its estimates to unequal and twisted boxes in \cite{canli}, and a hypothesis on the conventions made in that construction. None of these has been refereed. The coupling must be extremely weak, and the result says nothing about large $R$.
\end{abstract}

\noindent\fbox{\parbox{0.965\textwidth}{\small\textbf{How this was written and checked.} The statements, proofs, programs and text were produced by AI systems under the direction of the second author. A session of Anthropic Claude wrote the argument. A session of OpenAI Codex attacked it in successive rounds. We changed the text wherever we agreed that it had found an error, and the formula and gluing in Lemma~\ref{vortex} and the bound on $A_-$ in Section~\ref{loops} are due to it. This is not an independent review, and other errors may remain. \textbf{No person has checked the proof}, and it is not formalised.}}

\section{Setting and result}
Links carry $U\in SU(2)$ with Haar measure of mass one, and the weight is that of the Wilson action. Directions 3 and 4 form a torus of side $R$ with a twist $-1$ in the plane 34; directions 1 and 2 form a torus of side $\ell=2^j\cdot4R$. A twist in a plane is a sign $\zeta_p=-1$ on the plaquettes $p$ of that plane at one position; the action reads $\zeta_pU_p$, and the position does not matter. Write $r(U)=(2-\Tr U)^{1/2}$ for the distance from $U$ to $1$, and call $r(\zeta_pU_p)$ the \emph{chord} of $p$. In every condition and every action below the plaquette is read as $\zeta_pU_p$.

Let $Z^0_\ell$ and $Z^1_\ell$ be the partition functions without and with a further twist $-1$ in the plane 12, and $Z_\pm=\frac12(Z^0\pm Z^1)$. Put
\[
\Phi=\log\frac{Z_+}{Z_-},\qquad q=\frac{Z^1}{Z^0},\qquad D(n)=4\log Z_+(n)-\log Z_+(2n).
\]
Then $\Phi=\log\frac{1+q}{1-q}\ge2q$. The numbers $Z_\pm$ are traces of powers of positive operators.

\paragraph{The family.} Let $\mu$ be large, let $M$ be a power of $2$ with $(\log\mu)^4\le M\le(\log\mu)^5$, and let $a_0=R/M$. Fix a schedule of \cite{oai}: factors $L_m$, spacings $a_{m-1}=L_ma_m$, and stage constants. Write $s_m=\log(a_0/a_m)$, and let $\mu_m=\mu+bs_m$ be the reference inverse coupling of level $m$, with $b$ the one-loop coefficient. We require in addition
\begin{itemize}
\item[(S1)] the first stage, with $L_m=L$ fixed and independent of $\mu$, lasts until $s_m\ge\log\mu$;
\item[(S2)] a later stage is entered only when $L_m$, the constants $C_{L_m}$, $W_m$, $1/c_{L_m}$ of that stage, the noise coefficient $\eta_m$, and $10K_m$ are at most $s_{m-1}$, where $K_mr_m$ is the largest radius of the finitely many local formulas of one step and $r_m=(\log\mu_m)^2$.
\end{itemize}
Both only prolong stages, which \cite[p.~196]{oai} permits. The schedule and $M$ are fixed first; then the level $p$ of Section~\ref{fine}; then a cutoff $N\ge p$; and last a bare coupling $\beta_N$ for which the \emph{untwisted cube} of side $R$ has a trajectory inside $[\mu+\frac12bs_m,\mu+2bs_m]$ that ends at $\mu$ at level $0$ \cite[Lemma 16.2]{oai}. The same $\beta_N$ is used for every $\ell$ and every twist. We do not claim that $\mu$ is the coupling at length $R$: the construction cannot be continued to a fixed number of blocks across the torus as $\mu$ grows. The true coupling $\beta_m$ of any box below lies in $[\mu_m/2,2\mu_m]$. We write
\[
\vp_m=\exp((\log\log\mu_m)^2),\qquad t_m=\mu_m^{-1/2}\vp_m .
\]

\begin{thm}[conditional]\label{main}
Assume Inputs \ref{e1}--\ref{e5} and Hypothesis R of Section~\ref{conv}, for the family just described. There is $\mu_0$ such that for all $\mu\ge\mu_0$, all $N\ge p(\mu)$ and all $\ell=2^j\cdot 4R\ge\mu^2R$,
\[
\log\frac{Z_+}{Z_-}(\ell)\ \ge\ \Bigl(\frac{\ell}{R}\Bigr)^2\exp\bigl(-\mu^{1+o(1)}\bigr).
\]
Here $p(\mu)$ is the level fixed in Section~\ref{fine}, at which $R$ has $\mu^{1/4+o(1)}$ blocks. The right side does not depend on $N$.
\end{thm}
\begin{cor}[conditional]\label{area}
Under the same assumptions let $W=\frac12\Tr$, and let $C$ be a rectangular loop in the plane 12. With $N$ and $C$ fixed, $\limsup\langle W(C)\rangle\le\exp(-\sn\cdot\mathrm{area}(C))$ (physical area) as $\ell\to\infty$ along $2^j\cdot4R$, in the measure of $Z^0$, with $\sn R^2\ge\exp(-\mu^{1+o(1)})$ uniform in $N$.
\end{cor}

\begin{rem}[fixed cutoff]
At a fixed cutoff bounds of this kind are known and need none of the inputs. Let the lattice have $n_T$ sites across $T$ and $n_B$ plaquettes in $B$, with weight $\exp(\beta\sum_p\frac12\Tr\zeta_pU_p)$. Proposition 6.1 of \cite{ksr}, which is checked in Lean, says that for all $\beta>0$
\[
|Z_-|/Z_+\le\tanh(\beta n_T^2)^{n_B}.
\]
One multiplies each link in a direction of $B$ by a sign that does not depend on the point of $T$, and averages over the signs. Only the plaquettes in the plane 12 change, and one is left with a two-dimensional $\Z_2$ gauge theory with couplings $|h_p|\le\beta n_T^2$, for which $Z_\pm$ are the averages of $\prod_p\cosh h_p$ and $\prod_p\sinh h_p$ in the same positive measure. (The tool is older; see \cite{ty}, and \cite{rem} for a related bound.) At fixed compact lattice size, Theorems A and D of \cite{ksr} give thick-vortex bounds in terms of the minimum action in a column with vacuum boundary. This gives an upper bound on the exponential rate in $\beta$. Its identification with a fractional-instanton action remains open. Misumi \cite{mis} uses the sum over signs for Wilson loops on open rectangles, and notes that the resulting lower bound on the tension vanishes in physical units as $n_T\to\infty$ with $R$ fixed. The content of Theorem~\ref{main} is that the bound does not depend on the cutoff.
\end{rem}

\paragraph{What this is not.} There is no numerical $\mu_0$, and the couplings are far weaker than any that can be simulated: the proof of Proposition~\ref{good} needs at least $\exp(\frac15(\log\log\mu)^2)\ge1024(\log\mu)^{17}$ as we wrote it, in particular $\log\log\mu>85$. We did not try to improve this. The theorem does not cover an arbitrary schedule, or an arbitrary coupling called effective at $R$. We do not prove that a continuum limit exists. The method fails for large $R$, where the coupling at $a_0$ is no longer weak; the theorem gives no information on confinement or a gap in $\R^4$. The semiclassical picture on $\R^2\times T^2$ \cite{tu,bgs} predicts $\sn R^2\approx e^{-c\mu}$, which is consistent with our bound.

\section{Inputs}\label{inputs}
Page numbers refer to \cite{oai}. A working group has assessed formal theorems submitted with that work; we do not know of a refereed reading of the manuscript, and the estimates quoted here are taken from it as they stand. The files of \cite{canli} are papers written by AI systems; where they mention a referee, it is another AI session.
\begin{hyp}[one-period block construction \cite{oai}]\label{e1}
At each level the density of the block field is
\[
\exp\Bigl(vn-\beta A_{\rm base}-\sum_iI_i\Bigr)\sum\prod K ,
\]
with $n$ the number of blocks; the indicators in (7.4) are included in $I_i$. $A_{\rm base}$ is a sum of nonnegative terms, and contains $\frac12c_d\,r(U_p)^2$ for every unflagged plaquette, with $c_d>0$ depending only on the smoothing index (p.~45). A plaquette is \emph{flagged} if its chord exceeds $t_m$. Every $K$ contains a flag, the supports in one product are disjoint and together cover all flags, and $\sum_{K\ni x}\|K\|\le w_m=\exp(-\vp_m^{1/5})$. So the sum of products is $1$ if there are no flags, and otherwise at most $e^{nw_m}-1$. The $I_i$ are local, with a weighted norm at each root (p.~44) with exponent $a_s$ for the number of balls of radius $r_m$ in the support, and at each root
\begin{equation}\label{Ii}
\sum|I_i|\le C\bigl(\mu_mt_m^3+\mu_mt_m^4+\vp_m^Ct_m^2+\mu_m^{-11/10}\bigr).
\end{equation}
The blocking kernel is a product over links once the shared random selections are given; it is symmetric under reflections through block roots, with noise that is independent between separated regions and of finite total range (pp.~37--38, 340).
\end{hyp}
\begin{hyp}[unequal sides, ``H1'' \cite{canli}, \texttt{UNEQUAL.md}, Prop.~2.2 and Theorem U]\label{e2}
The step and the bounds of Input~\ref{e1}, including those on complex disks in the coupling, hold uniformly in untwisted boxes whose sides are multiples of four and whose shortest side is above the period threshold. At equal bare coupling a box and the cube with the same shortest side have the same couplings and the same small terms at every level, and at levels $0$ and $p$ (Section~\ref{fine}) their scalars $v$ differ by at most $\Lambda\le\exp(-c(\log\mu)^2)$ if the shortest side has at least $(\log\mu)^4$ blocks of that level. (Theorem~U(iv) states this at level $0$. At level $p$ one sums the one-step differences U(iii) over $m>p$ with weights $(a_p/a_{m-1})^4$, as in Lemma~\ref{levels}.)
\end{hyp}
\begin{hyp}[two cubes \cite{canli}, \texttt{ML1\_PROOF.md}, clauses (a)--(e) with its Section 12]\label{e3}
At equal bare coupling the step is Lipschitz in its inputs, with a Lipschitz scalar, up to an error $\theta_m$ that is recalled in the proof of Lemma~\ref{levels}. Its period threshold holds, in particular $20(2C_Lr+1)$ is at most the side.
\end{hyp}
\begin{hyp}[twist \cite{canli}, \texttt{CORRIDOR.md}, Theorem 3.2 and Sections 4--6 and 8]\label{e4}
The bounds of Inputs~\ref{e1} and~\ref{e2} hold in twisted boxes, with $\zeta_pU_p$ in every test (Gap Lemmas 1--3 there). This includes that, for fixed random selections, the predictor changes only by signs when the twist sheet is moved. At equal bare coupling a box with any twist has the couplings and the small terms of the same box without twist, and at levels $0$ and $p$ the scalars differ by at most $\Lambda$. At level $0$, in the boxes $(4R)^2\times R^2$ and $(8R)^2\times R^2$: $Z\le\exp(vn+o(1))$ without the twist 34; $Z^0,Z_\pm\ge\exp(vn-Cn\log\mu)$ with it; and $D(4R)\le10^{-3}$ for large $\mu$.
\end{hyp}
\begin{hyp}[duplication \cite{canli}, \texttt{CORRIDOR.md}, Proposition 6.3]\label{e5}
If $D(n)\le1/88$ then $D(2n)\le13D(n)^2$.
\end{hyp}
Hence the scalars of two untwisted boxes with shortest side $R$ differ by at most $2\Lambda$, and those of one box with and without the twist 12, both with the twist 34, by at most $2\Lambda$.

In Input~\ref{e4} the limit of the Gaussian term is $3.27993\cdot10^{-4}$; we recomputed it by a different route. For untwisted cubes a statement containing the exact density and its bounds has been published in Lean together with \cite{oai}. We read the definitions and did not compile it. That statement does not cover unequal or twisted boxes, Hypothesis R, the quantifier ``for all large $\mu$'' or the complex disks; these exist only on paper.

\section{Two elementary reductions}
\begin{prop}\label{dup}
Let $D(n)\le1/88$. For $n'=2^in$,\quad $\Phi(n')/n'^2\ge\bigl(\Phi(n)-\tfrac13D(n)\bigr)/n^2$.
\end{prop}
\begin{proof}
Traces of powers of a positive operator give $Z_\pm(2T,W)\le Z_\pm(T,W)^2$ in both directions, so $D\ge0$, $\log Z_-(2n)\le4\log Z_-(n)$ and $\Phi(2n)\ge4\Phi(n)-D(n)$. By Input~\ref{e5}, $D(2^in)\le(44D(n))^{2^i}/44\le D(n)$. Iterate and sum $\sum_{i\ge1}4^{-i}=\frac13$.
\end{proof}
\begin{prop}\label{chess}
Let $\ell=2^k\cdot8R$ with $k\ge0$. Let $0\le f\le1$ be a function of the fields in the interior of one tile $4R\times4R$ of the base, over all of the small torus, and let $P^0_\ell$ be the measure of $Z^0_\ell$. Then $P^0_\ell(f)\le(2P^0_{8R}(f))^{1/4}e^{D(8R)/12}$.
\end{prop}
\begin{proof}
Let $T=(\ell/4R)^2=4^{k+1}$. Reflections in directions 1 and 2 give $P^0_\ell(f)\le[Z^0_\ell(\text{all})/Z^0_\ell]^{1/T}$, where ``all'' means $f$, reflected alternately, in every tile. The transfer operator over two adjacent strips is a strip times its adjoint, hence positive, and traces of powers give $Z^0_\ell(\text{all})\le Z^0_{8R}(\text{all})^{T/4}$. Also $Z^0_\ell\ge Z_+(\ell)$, and
\[
\log Z_+(\ell)=\tfrac T4\log Z_+(8R)-\tfrac T{16}\sum_{i=0}^{k-1}4^{-i}D(2^i\cdot8R)\ge\tfrac T4\log Z_+(8R)-\tfrac T{12}D(8R),
\]
because $0\le D(2^i\cdot 8R)\le D(8R)$ by Inputs~\ref{e4} and~\ref{e5} (the sum is empty for $k=0$). Finally $Z_+(8R)\ge\frac12Z^0_{8R}$ and $Z^0_{8R}(\text{all})\le Z^0_{8R}(f)$.
\end{proof}

\section{A good event at a fine level}\label{fine}
Let $p$ be the first level with $M_1^2t_p\ge C_1$, where $M_1=R/a_p$ and $C_1$ is fixed in Section~\ref{insert}. For $\mu$ large the crossing happens in the first stage: $M_1^2t_p\le L^2C_1$, $M_1=\mu^{1/4+o(1)}$ and $s_p\le\frac14\log\mu+O(1)$. By (S1), $L$, $C_L$ and $c_L$ do not depend on $\mu$ up to level $p$. From here on $t,\vp,w,r$ without index are those of level $p$, and $t'=t\vp^{-1/2}$.

Let $\ell$ be the first $2^j\cdot4R\ge\mu^2R$, and let $G$ be the event that no plaquette of level $p$ has chord larger than $t'$. On $G$ there are no flags.
\begin{prop}\label{good}
$P^0_\ell(G)\ge\frac12$ for $\mu$ large.
\end{prop}
\begin{proof}
\emph{(i) Admissible events.} Consider the event that some plaquette of level $p$, well inside a tile, has chord $>t'$. Given the microscopic field, it depends on local noise of total range $O(a_p)$ over all levels (p.~340). Noises of separate tiles are independent and their law is invariant under reflections through block roots. So its conditional probability given the microscopic field may be used as $f$. The noise has the same law in all boxes with shortest side $R$, since they share their couplings. Plaquettes near the edges are covered by shifted tilings.

\emph{(ii) Second chessboard.} By Proposition~\ref{chess} it is enough to work in $(8R)^2\times R^2$. Use tiles of side $s=L^k$ blocks in all four directions, with $k$ least such that $s\ge(\log\mu)^4$; $s$ is odd and the number of tiles per side is a multiple of four, because $M$ is a power of two. Let $T'=64(M_1/s)^4$ be the number of tiles. The event ``some bad plaquette in the tile of the base'' is covered by at most $16T'$ events, one for each small tile and each of $16$ shifts by $\lfloor s/2\rfloor$. Let $F$ be the conditional probability of one of them given the microscopic field: a function with values in $[0,1]$, of the corrected plaquettes and signed loops in the interior of one small tile.

\emph{(iii) The twist enters once.} Let the tile of $F$ lie in the half $A$ between the reflection planes $x_3=0$ and $x_3=R/2$. Put the twist 34 on the plaquettes at $x_4=0$ with initial vertex $x_3=c$ in $A$. Cauchy--Schwarz for this reflection gives
\[
Z_{\rm tw}(F)\le Z\bigl(A_{\rm tw}F\cdot\vartheta(A_{\rm tw}F)\bigr)^{1/2}\,Z_{\rm untw}^{1/2}.
\]
The reflection sends the edge $[c,c+1]$ to $[-c-1,-c]$, so in the first factor there are two sheets, at $c$ and $-c-1$. The substitution $U_4\to-U_4$ on the links with $x_4=0$, $-c\le x_3\le c$, with the induced signs in all intermediate fields and the same random selections, removes both and changes neither $F$ nor $\vartheta F$. What remains is untwisted, and the chessboard estimate gives $Z_{\rm untw}(F\,\vartheta F)\le Z_{\rm untw}\,(Z_{\rm untw}(\text{all})/Z_{\rm untw})^{2/T'}$. Hence
\[
P_{\rm tw}(F)\le\frac{Z_{\rm untw}}{Z_{\rm tw}}\Bigl(\frac{Z_{\rm untw}(\text{all})}{Z_{\rm untw}}\Bigr)^{1/T'} ,
\]
with the first quotient only once. It is a quotient of partition functions of the microscopic lattice, so it may be estimated at level $0$, where $n=64M^4$ and Input~\ref{e4} gives at most $\exp((\log\mu)^C)$. At level $p$ the same estimate would be useless.

\emph{(iv) One small torus.} Traces of powers give $Z_{\rm untw}(\text{all})\le Z_{4s}(\text{all})^{T'/256}$, where $Z_{4s}$ belongs to the untwisted torus of side $4s$ blocks, which has $256$ tiles. In that torus, either there is a flag, and by Input~\ref{e1} that part of the density is at most $e^{v'n_s}e^{o(1)}(e^{n_sw}-1)$; or there is none but some chord exceeds $t'$, and then $\beta_pA_{\rm base}\ge\frac12\beta_pc_dt'^2\ge\frac14c_d\vp$. Here $n_s=(4s)^4$ is polylogarithmic, so by (\ref{Ii}) the $I_i$ contribute $o(1)$. So $Z_{4s}(\text{all})\le e^{v'n_s+(\log\mu)^C}w$ in the scalar $v'$ of the small torus, after the change of noise of Lemma~\ref{levels}. For the denominator restrict all links of the box $(8R)^2\times R^2$ to distance $c/\mu$ from $1$; with $n_B=64M_1^4=(T'/256)\,n_s$ blocks this gives $\log Z_{\rm untw}\ge v''n_B-Cn_B\log\mu$, a loss of $Cs^4\log\mu$ per tile. The scalars $v',v''$ are not equal. They are compared by Input~\ref{e2} (box to cube $R$) and Lemma~\ref{levels} (cube $R$ to cube $4s$), with an error $O(s^4e^{-c(\log\mu)^2})$ per tile. Altogether $P_{\rm tw}(F)\le\exp((\log\mu)^C)\,w^{1/256}$.

\emph{(v) Sum.} Sum the $16T'$ bounds and take the fourth root of Proposition~\ref{chess}: each tile of the base is bad with probability at most $\mu^{C}\exp((\log\mu)^C)\,w^{1/1024}$. There are at most $C\mu^4$ tiles and shifts. Since $\vp^{1/5}=\exp(\frac15(\log\log\mu_p)^2)$ exceeds every power of $\log\mu$, the total tends to $0$.
\end{proof}

\begin{lem}\label{levels}
Rename level $p+k$ as $k$. At equal bare coupling, the untwisted cubes of side $R$ and of side $4s$ blocks of level $p$ satisfy $|v_p-v_p'|\le\exp(-c(\log\mu)^2)$, and the coupling of the small cube stays in the band $[\mu_m/2,2\mu_m]$. In the small cube, replacing its noise couplings by those of the large one multiplies the probability of any event by at most $\exp(\exp(-c(\log\mu)^2))$.
\end{lem}
\begin{proof}
Renaming is consistent, since $\mu_{p+k}=\mu_p+b(s_{p+k}-s_p)$, and $4s$ is a multiple of four. Let $X=X_m=4s\,a_p/a_{m-1}=4s\,e^{u}$ with $u=s_{m-1}-s_p$: this is the side of the small cube in blocks of level $m-1$. In the first stage $X\ge(\log\mu)^4$, while $r_{m-1}\le C(\log\mu)^2$ and $K_m$, $C_L$ are fixed. In later stages $u\ge\frac12\log\mu$ and, by (S2), $K_m$, $C_{L_m}$, $1/c_{L_m}\le s_{m-1}\le\frac14\log\mu+O(1)+u$, while $r_{m-1}\le C(\log\mu+u)^2$. So for $\mu$ large $X\ge10K_m\max(r_{m-1},r_m)$ and $X\ge20(2C_{L_m}r_{m-1}+1)$ at every level, and the step applies to the small cube as long as its coupling is in the band.

Let $\delta_m\ge0$ be the absolute difference of the couplings of the two cubes. Let $\Delta_m$ be the norm of the difference of their terms, restricted as in \texttt{ML1\_PROOF.md}, Definition 2.3, to translation classes of diameter less than
\[
\Bigl[\frac1{20}+\sum_{p\le j<m}\frac{a_j}{4s\,a_p}\Bigr]\cdot\frac{4s\,a_p}{a_m}
\]
sites of level $m$, the same absolute bound in both cubes. (This is not the class of small terms of Section~\ref{conv}.) Let $\nu=\frac1{50}$ and let $\rho_m=c\mu_m^{1-\eps}$ be the radius of the coupling disk (pp.~201, 212). Input~\ref{e3} reads
\begin{gather*}
\Delta_{m-1}\le\tfrac13\Delta_m+\tfrac{\delta_m}{4\rho_m}+\theta_m,\qquad
\delta_{m-1}\le\bigl(1+\mu_m^{-1/10+\nu}/\rho_m\bigr)\delta_m+2\mu_m^{-1/10+\nu}\Delta_m+\theta_m,\\
\theta_m\le C_{L_m}\mu_m^{\nu}\vp_m^2\bigl[e^{-a_sX/(60r_{m-1})}+e^{-c_{L_m}X}\bigr],
\end{gather*}
with $\Delta=\delta=0$ at the cutoff. The two rates cannot be merged into one, as $c_{L_m}r_{m-1}$ may be small. By the bounds on $X$ just given, with $y_m=c(\log\mu)^2(a_p/a_{m-1})^{1/2}$ and $c$ small, $\theta_m\le e^{-2y_m}$ for all $m>p$. Since $L_m\ge3$, $y_{m+1}\ge\sqrt3\,y_m$. If $\Delta_m+\delta_m\le e^{-y_{m+1}}$, then
\[
\Delta_{m-1}+\delta_{m-1}\le2e^{-\sqrt3y_m}+2e^{-2y_m}\le e^{-y_m}
\]
for $\mu$ large. The trajectory of the cube of side $R$ keeps a distance at least $\mu/2$ from the edges of the band, so the downward induction from the cutoff proves that the small cube never leaves it. The scalars of level $p$ differ by at most
\[
\sum_{m>p}(a_p/a_{m-1})^4\bigl[\theta_m+W_m(\Delta_m+\delta_m)\bigr].
\]
The logarithmic derivative of the kernel of one link in its coupling is at most $2\eta_m$, so the noise factor is at most $\exp(\sum_{m>p}2\eta_m\delta_m\cdot4(4s)^4(a_p/a_{m-1})^4)$. Both sums have the stated size, as $y_m$ carries a power of $a_p/a_{m-1}$.
\end{proof}

\section{Inserting one vortex}\label{insert}
Let $\Gamma$ be the flat connection on the small torus with holonomies $i$ and $j$, constant along the base.
\begin{lem}\label{vortex}
There is a constant $C_v$ such that, on every lattice with $M_1$ sites across $T$ and $M_1$ large enough, there is a configuration that equals $\Gamma$ outside a disk of the base of radius $R$ and its collar, has a twist $-1$ in the plane 12 at the central plaquette, and has all corrected chords at most $C_v/M_1^2$.
\end{lem}
\begin{proof}
Let $x,y$ be the coordinates on $T$ divided by $R$, let $(\rho,\theta)$ be polar coordinates in the base, and let
\[
n(x,y)=\frac{(\cos\pi y,\ \cos\pi x,\ \sin\pi x\sin\pi y)}{\sqrt{1+\cos^2\pi x\cos^2\pi y}}\in S^2\subset\operatorname{span}(i,j,k).
\]
The numerator has the length in the denominator, so $n$ is smooth. Moving $x$ or $y$ by one changes $n$ by $\Ad i$ or $\Ad j$. Put $g=\cos\frac\theta2+n\sin\frac\theta2$. It changes sign around the centre, and $g^{-1}dg$ is single valued away from it. Let $\chi(\rho)$ vanish near $0$ and equal $1$ in a collar around $\rho=R$ that is wider than one lattice step. The connection $\chi g^{-1}dg$ is smooth, does not depend on the lattice, and scales with $R$, so its curvature is $O(R^{-2})$. Let $U_{uv}$ be its transport along links. Place the centre inside a plaquette 12, choose a branch $g_u$ at each vertex of the cover, and let $s_{uv}=\pm1$ compare $g_v$ with the continuation of $g_u$ along the link. On the disk and its collar define
\[
W_{uv}=s_{uv}\,g_u\,U_{uv}\,g_v^{-1}.
\]
In the collar $U_{uv}=s_{uv}g_u^{-1}g_v$, so $W_{uv}=1$ for every link, including those that cross the ray where $g$ jumps. $W$ descends to $T$ through conjugation by $i$ and $j$, and there it is $\Gamma$ in the collar, so it can be continued by $\Gamma$. The product of $s$ around a plaquette is $-1$ exactly for the central plaquette, for each $(x_3,x_4)$; this is where the twist 12 is put. The signs $s$ are not continued beyond the collar; on a closed torus their product could not be $-1$ at a single plaquette. With both sheets in place, $\zeta_{34}\zeta_{12}W_p$ is conjugate to the lifted plaquette of $U$, also at the centre, where $W_p=-1$. The chord of $U_p$ is $O(M_1^{-2})$ by integrating the curvature over the square.
\end{proof}
Fix $C_1\ge8C_v$, so that $C_v/M_1^2\le t/8$.

\begin{prop}\label{ins}
Fix concentric regions $Q\subset Q'$ of the base times $T$, of diameter $O(R)$, and the position of the twist sheet, all independent of the field; $Q$ contains the disk and collar of Lemma~\ref{vortex}, surrounded by a ramp of width of order $R$, and the sheet 12 sits at the central plaquette of the disk, for all $(x_3,x_4)$, far from the boundary of $Q$. For $\mu$ large and every $V\in G$ there is a configuration $W$ with a twist $-1$ in the plane 12 at that position, equal to $V$ outside $Q$, for which every plaquette containing a link of $Q$ has corrected chord at most $t/8$.
\end{prop}
\begin{proof}
Let $x$ count sites along $T$, so that a period is $M_1$. Work on the cover of $T$ over $Q'$, in a comb gauge based at the origin. On the translates $|n|\le3$ of the fundamental cell all links are within $CM_1t'$ of $1$. (This fails on distant translates.) There the transition functions $G_n(x)$ vary by at most $CM_1t'$ per link, and $G_{10}$, $G_{01}$ anticommute up to $CM_1^2t'\to0$. By \texttt{CORRIDOR.md}, Lemma 4.2, a global rotation brings them near $i$ and $j$. Let $W(n)$ be the corresponding product of $i$ and $j$. Choose a smooth partition of unity $\sum_n\varphi(x/M_1+n)=1$ with support so small that in the fundamental cell and on the links next to it only $|n|\le3$ contribute, and let
\[
h(x)=\mathcal P\Bigl[\sum_n\varphi(x/M_1+n)\,W(n)^{-1}G_n(x)\Bigr],
\]
with $\mathcal P$ the projection to $SU(2)$. $G$ and $W$ have the same composition rule and signs, hence $h(x+M_1m)=W(m)h(x)G_m(x)^{-1}$ exactly. We estimate $h$ in the fundamental cell and extend it by this identity. In $\nabla h$ there are two kinds of terms. Where the weights are differentiated, $\sum_n\nabla\varphi=0$ allows us to subtract $1$ from $W(n)^{-1}G_n=1+O(M_1^2t')$, which with the factor $1/M_1$ gives $O(M_1t')$; the others are $\sum\varphi W(n)^{-1}\nabla G_n=O(M_1t')$. So $|\nabla h|\le CM_1t'$. In the gauge $h$ the field is $V=e^A\Gamma$ with $|A|\le CM_1t'$. Replace $A$ by $\chi A$, with $\chi$ falling from $1$ near the edge of $Q$ to $0$ inside over a distance of order $M_1$. The new chords are at most $C(t'+(M_1t')^2)\le t/8$ for $\mu$ large, since $M_1^2t'\le C\vp^{-1/2}$. The disk and its collar lie where the field now equals $\Gamma$; insert Lemma~\ref{vortex}, and undo the gauge. Where $W=V$, chords are at most $t'\le t/8$.
\end{proof}

\section{Comparison and end of the proof}
\begin{prop}\label{comp}
Let $0<c\le1/16$ be fixed. For $V\in G$ and $W$ as in Proposition~\ref{ins} the following holds. Let $W'$ have links within $ct$ of those of $W$ in $Q$ and equal those of $V$ outside. If $\rho^0$, $\rho^1$ are the densities at level $p$ without and with the twist 12, then $\rho^1(W')\ge e^{-P_1}\rho^0(V)$ with $P_1\le CM_1^4\vp^C$.
\end{prop}
\begin{proof}
Neither field has flags: a plaquette with a link of $Q$ has chord at most $t/8+4ct\le t$, including the one at the tip of the twist sheet, and the others are those of $V$. So both forced sums equal $1$. By Inputs~\ref{e2} and~\ref{e4} the coupling and the small terms are the same functions, and the scalars contribute at most $2n(\ell)\Lambda\to0$, as $n(\ell)=(\ell/R)^2M_1^4\le4\mu^4M_1^4$. (This is used only for the first base $\ell$.) Let $Q^+$ consist of $Q$ and the adjacent plaquettes; it contains the twist sheet.

\emph{Small terms} change only if they meet $Q^+$; their anchors lie within $CM_1$ of it, and they sum to at most $CM_1^4\vp^C$. \emph{Large terms} may differ everywhere, but have diameter at least $M_1/5$. In the weighted norm (p.~44) they sum to at most $n(\ell)\exp(-a_sM_1/(15r))\to0$; the three canonical families are weighted by the true length of their paths, their diameter is at most $C(r+\text{length})$, and their large members sum to at most $Cn(\ell)(\mu t^3+\mu t^4+\vp^Ct^2)e^{-c'M_1}\to0$. \emph{The direct costs} $\frac12c_dr(\zeta_pU_p)^2$ change only on $Q^+$, by at most $C\mu t^2|Q^+|$. \emph{The rows} of $A_{\rm base}$ have the form $\frac12|B_x|^2$, $B_x=\sum_q\ell(x,q)\Ad(\text{path})\,k(\zeta_qU_q)$ with exponentially decaying $\ell$. A summand changes only if its plaquette or its path meets $Q^+$, so $|B_x-B_x'|\le Cte^{-c\,\mathrm{dist}(x,Q^+)}$, and since $|B_x|\le Ct$ their total change is also at most $C\mu t^2|Q^+|$. The row selectors are $1$ for both fields. The constants are fixed in the order $a_s$; $L$; $C_1$ and $c$; $\mu$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
A ball of chord radius $h\le0.1$ in $SU(2)$ has Haar measure at least $0.2h^3$. For fixed links outside $Q$ and every good $V$ inside, Proposition~\ref{comp} bounds the integral of $\rho^1$ over the links of $Q$ below by $(0.2(ct)^3)^{b}e^{-P_1}\rho^0(V)$, with $b\le CM_1^4$ links. Integrate this over the good interiors of $V$, a set of mass at most $1$, without dividing by that mass; no injectivity of the insertion is needed. Then integrate over the outside:
\[
Z^1_\ell\ge e^{-P_0}P^0_\ell(G)Z^0_\ell,\qquad P_0\le CM_1^4\vp^C=\mu^{1+o(1)} .
\]
By Proposition~\ref{good}, $q(\ell)\ge\frac12e^{-P_0}$ and $\Phi(\ell)\ge e^{-P_0}$, for the first $\ell=2^j\cdot4R\ge\mu^2R$. By Inputs~\ref{e4} and \ref{e5}, $D(\ell)\le\frac1{44}(0.044)^{\ell/(4R)}\le e^{-c\mu^2}$, much less than $e^{-P_0}$. Proposition~\ref{dup} gives, for every $\ell'=2^i\ell$,
\[
\frac{\Phi(\ell')}{\ell'^2}\ge\frac{e^{-P_0}}{2\ell^2}\ge\frac{e^{-P_0}}{8\mu^4R^2}. \qedhere
\]
\end{proof}

\section{From the flux to Wilson loops}\label{loops}
The idea of bounding loops by the flux free energy is that of Tomboulis and Yaffe \cite{ty}. Fix the lattice and count lengths in lattice units: base $N_b\times N_b$, loop $C$ of sides $L_C$ and $T_C$ in directions 1 and 2. For $C$ smaller than the base let $Z^{\rm in}[W]$, $Z^{\rm out}[W]$ be the integrals of $W(C)$ with the twist 12 placed inside or outside $C$. Moving it across $C$ changes the sign, so $Z^{\rm in}[W]=-Z^{\rm out}[W]$. Let $A_\pm=\frac12(Z^0[W]\mp Z^{\rm in}[W])$, so that $Z^0[W]=A_++A_-$. In $A_+$ the flux outside $C$ is even, in $A_-$ it is odd.
\begin{prop}
$A_\pm\ge0$,\quad $A_+/Z_+\le(4Z_-/Z_+)^{L_CT_C/N_b^2}$,\quad $A_-/Z_+\le(Z_-/Z_+)^{1-T_C/N_b}$.
\end{prop}
\begin{proof}
\emph{Traces.} Take direction 2 as time, and let $\mathcal T$ be the transfer operator before projection to gauge invariant states. It is positive: the kernel of the time-like plaquettes has positive character coefficients, and the space-like plaquettes, including the twist 34, enter as a positive multiplication on each side. Let $\mathcal H$ be the gauge invariant space, $\mathcal H'$ the space with two opposite charges at distance $L_C$, and $X\phi=\phi S/\sqrt2$, with $S$ the transport between the charges, so that $X^*X=1$. Let $P_\pm$ be the projections of $\mathcal H$ to even and odd flux. Then
\[
A_\pm=\Tr\bigl[\mathcal T^{N_b-T_C}P_\pm X^*\mathcal T^{T_C}X\bigr].
\]
After diagonalisation this is a sum of exponentials in $T_C$ with nonnegative coefficients. It holds for $0\le T_C\le N_b$. When $C$ fills the base in both directions there is no place outside $C$ for the sheet, and then the trace is the definition of $A_\pm$. So $A_\pm\ge0$, $\log A_\pm$ is convex in $T_C$, and $A_\pm=Z_\pm$ at $T_C=0$.

\emph{The other side.} At $T_C=N_b$ the two horizontal sides lie on the same links but do not cancel, because the holonomies of the vertical sides stand between them. Take now direction 1 as time. The two charges sit at one site, and $Y\phi=\phi P_2/\sqrt2$, where $P_2$ is the holonomy around direction 2 through that site. The centre flip changes the sign of $P_2$, so $Y$ maps the even sector to the odd charged sector, and
\[
A_+(L_C,N_b)=\Tr\bigl[\mathcal T^{N_b-L_C}P_+Y^*\mathcal T^{L_C}Y\bigr]
\]
is log-convex in $L_C\in[0,N_b]$, with value $Z_+$ at $L_C=0$. The two convexities give $A_+(L_C,T_C)/Z_+\le[A_+(N_b,N_b)/Z_+]^{L_CT_C/N_b^2}$.

\emph{The loop that covers the torus.} By cyclicity $A_+(N_b,N_b)=\Tr_{\mathcal H'}(\mathcal T^{N_b}\,YP_+Y^*)$. Since $Y^*Y=1$ and $Y$ maps even to odd, $YP_+Y^*$ is a projection inside the odd charged sector $\mathcal H'_-$, which $\mathcal T$ preserves, so $A_+(N_b,N_b)\le\Tr_{\mathcal H'_-}\mathcal T^{N_b}$. This trace equals the partition function of the odd sector with $|\Tr P_1|^2$ inserted, $P_1$ being the holonomy around direction 1. With direction 2 as time again, $|\Tr P_1|^2$ is a multiplication operator with values in $[0,4]$ that commutes with the parity, so the trace is at most $4Z_-$.

\emph{The odd exterior.} Here $L_C<N_b$. At $T_C=N_b$ a column of the base remains outside $C$, so $A_-=\frac12(Z^0[W]+Z^{\rm in}[W])$ still holds, with the sheet inside, and $|W|\le1$ gives $A_-\le\frac12(Z^0+Z^1)=Z_+$. Convexity of $\log A_-$ between this and $A_-=Z_-$ at $T_C=0$ gives the bound.
\end{proof}
\begin{proof}[Proof of Corollary~\ref{area}]
Since $Z^0\ge Z_+$, $0\le\langle W(C)\rangle\le(4e^{-\Phi})^{L_CT_C/N_b^2}+e^{-\Phi(1-T_C/N_b)}$. By Theorem~\ref{main}, $\Phi\ge\sn a^2N_b^2$ along $\ell=2^j\cdot4R$, with $a$ the lattice spacing. Let $N_b\to\infty$.
\end{proof}

\section{Hypothesis R: the conventions of the construction}\label{conv}
The construction of \cite{oai} makes many arbitrary choices: shortest paths, anchors, boxes that contain a term, orders of lists, extensions. Inputs~\ref{e2} and~\ref{e4} say that boxes with the same shortest side have \emph{the same} small terms (Input~\ref{e3} only bounds differences), which requires that these choices be made in the same way. Call a term \emph{small} at level $m$ if the diameter of its complete support is below $\kappa_m\ell_0$, with $\ell_0$ the shortest side and $\kappa_m=\frac15+\sum_{j<m}a_j/\ell_0<\frac14$. The whole history of a small term, with every predicate that was tested, lifts to a set of diameter below $\ell_0/3$, because the fraction of the side grows by less than one block of the final level when one goes back through the levels.

\medskip\noindent\textbf{Hypothesis R.} \emph{(a) One set of rules is fixed on $\Z^4$ and used at once in all boxes and at all levels for data that lift with diameter below $\ell_0/3$. The rules commute with block translations, do not look at the field, the coupling or the box, and satisfy every identity between choices that \cite{oai} requires. (b) No definition in \cite{oai} that enters a small term looks at the box, apart from the test whether a term winds, which looks only at the shortest side. (c) In each box the choices for large terms can be made so that the exact step holds, the whole family is covariant under translations of the box (in a twisted box, if the twist sheet is moved as well), boxes whose sides are permuted have correspondingly permuted densities, and the bounds of Inputs~\ref{e1}--\ref{e4} hold uniformly.}

\medskip
Part (c) is needed because the files of \cite{canli} are written under conventions S and $\mathrm S_H$ that fix \emph{all} choices on the cover, not only those for small terms, and they use this: translation covariance turns the average of all constants $F_i(1)$ into a sum at one root, and $\mathrm S_H$ gives the covariance of the full density between boxes with permuted sides. Those proofs do not identify large terms one by one between different boxes, but bound them at each root. In \cite{oai} the anchor of a result is kept as part of its label, together with its translated images (p.~156), which is how covariance is kept there. We have not written out a proof that the restricted rules can replace S and $\mathrm S_H$ throughout, and therefore state (c) as a hypothesis. A reader who prefers may assume S and $\mathrm S_H$ as they stand.

We believe Hypothesis R and can support it, but do not prove it. A finite nonempty subset of $\Z^4$ is fixed by no nontrivial translation, so a choice for a single term can always be made once per orbit. Choices that are tied to each other need more. (If each site must choose a bit and each edge requires different bits, every edge has a solution and no translation covariant rule exists.) Where \cite{oai} prescribes a rule, that rule is kept. For choices it leaves free, the lexicographic order of $\Z^4$ is translation invariant, and the following satisfies the ties that we found.
\begin{itemize}
\item \emph{Shortest paths} go from the lexicographically smaller to the larger endpoint, in the axes 1, 2, 3, 4. The path of an adjoint is the reverse of the path itself (pp.~40, 70), not a new application of the recipe. If a path is changed later, the difference is kept as a term (pp.~182--183).
\item \emph{Common indicator boxes} on pp.~169, 181--185 and 187--188 are cubes about the root, one radius $B\,r$ per operation and degree, with $B$ fixed after $L$. Terms collected at one root must share the box (p.~183), and differences of indicators are kept. The Bianchi step (p.~184) moves the root by one site and is a separate operation with a larger cube. The region of the clover on pp.~187--188 stays a small neighbourhood of the root, the same for what is removed and what is put back.
\item \emph{Where no box may be filled.} On pp.~141, 148, 161--166 and 189 the supports of \cite{oai} are kept, since a cube would lose a constant that must be chosen before $L$. The windows of p.~124 and the radius $20r$ of p.~143 are also kept.
\item \emph{Anchors, free lists and comb axes} follow the lexicographic order where \cite{oai} leaves them free. In (13.4) the anchor is the projection of the incoming anchor, even if the support has smaller points. Indices of a chain are never reordered and repetitions are kept. Linear operators are the fixed ones of \cite{oai}, not chosen entry by entry.
\item \emph{Random trees, frames and samples} are not choices. There is one variable per physical site or link, one substitute where a probability vanishes (p.~134), and one frozen value for all copies (pp.~120, 153). The geometry is fixed before they are drawn (p.~177).
\item \emph{Other axis orders} are treated as separate complete channels, as in \cite{oai}.
\end{itemize}
What could fail is that a further tie, or a definition that sees the box, has been overlooked. We searched pp.~30--217 for them. A second AI system, which knew an earlier version of our argument, listed the shared choices on pp.~36--217 before seeing the present rules. Neither search is a certificate. \textbf{This is the first question we would put to a reader who knows \cite{oai}.}

\paragraph{Constants and Hessians.} In \cite{oai} the value $F_i(1)$ at the trivial field is removed from every term. In a twisted box that field does not exist globally; we remove $F_i(1)$, evaluated in a lifted patch, from the small terms and nothing from the others, whose size is already bounded. Untwisted boxes are left exactly as in \cite{oai}. The affine Hessian is removed only from terms of radius below one tenth of the shortest side, in all boxes, and the radius is measured before the clover is added. The base action that is put back contains all its path lengths, including those that wind.

\section{Limits of the method, and checks}
\emph{Limits.} The steps used here are not available in the following cases, as they should not be. For $U(1)$, $D(4R)$ is not small because of the massless photon, and Input~\ref{e4} fails. Without the twist 34 the flat connections form a continuous family, and the reduction to one pair $i,j$ in the proof of Proposition~\ref{ins} fails. In five dimensions no coupling is kept fixed by refinement. For large $R$ the coupling at $a_0$ is not weak.

\emph{Numerical checks.} They test single steps and prove nothing about the theorem. Several first runs failed, because of our programs or our thresholds, and were repeated with rules fixed in advance. The programs are in the ancillary files. Lemma~\ref{vortex} was built on lattices with $M_1=8,12,16$: links in the collar are $1$ to $10^{-15}$, the central plaquette is $-1$, and the largest corrected chord times $M_1^2$ is $7.658$, $7.588$, $7.805$; without the signs $s_{uv}$, or with the sheet moved by one plaquette, the check fails as it should. In that program the connection is interpolated with the value of $\chi$ at the middle of each link, not integrated. The bound of (iii) with the factor used once was evaluated on three-dimensional models with two finite subgroups of $SU(2)$, as finite sums with relative tolerance $10^{-9}$: 144 cases, no failure; without the factor, 18 fail. The removal of the two sheets in (iii) was tested in 527 cases. The convexities and the bound on $A_+$ of Section~\ref{loops} were tested in two-dimensional $SU(2)$, with truncated character sums, and in three dimensions with the quaternion group; the bound on $A_-$ in four dimensions with the same group, 135 cases, no failure. The path and anchor rules of Section~\ref{conv} were tested in 20{,}000 random cases. The bound of the remark in Section~1 was exhaustively enumerated and evaluated numerically for the quaternion group in four dimensions with $n_T=1$ and one or two base plaquettes: 18 cases, no failure. With constants set to unfavourable values, all the conditions on $\mu$ used in the proof hold together once $\log\log\mu$ is large enough. Proposition~\ref{comp} has no numerical test beyond the decay of the rows of $A_{\rm base}$, and Hypothesis~R none beyond the rules just named.

\emph{Prior work.} We searched preprint servers and public repositories up to 29 December 2026 and did not find this statement. That is not proof that it is new. The nearest results that we know are these. Kiichi, Shiori and Rin \cite{ksr} prove a lower bound on $\log(Z_+/Z_-)$ proportional to the area of $B$, in the same geometry, on a lattice with a fixed number of sites across $T$. In their Theorem A they insert a thick vortex block by block, bound the loss by the volume of a ball around it, and combine the blocks with a chessboard estimate; our argument has the same outline at the level $p$. Their Theorem D replaces the chessboard estimate by a supremum over frames. They state that nothing in their paper bears on the continuum limit, and that apart from one weak bound nothing is uniform in the number of sites. The new part here is the control of the insertion in the block-spin construction, which makes the bound uniform in the cutoff, at the price of the inputs and of Hypothesis~R. Misumi \cite{mis} proves, also for a fixed number of sites, a gap, a bound state and an area law for Wilson loops whose lower bound on the physical string tension tends to zero as the cutoff is removed. \cite{canli} derives, from the same construction as here, a lower bound $0.78/R$ on the gap in the sectors it treats in this geometry, and states that it does not have the tension.


\begin{thebibliography}{9}\small
\bibitem{bgs} G. Bergner, A. Gonz\'alez-Arroyo, I. Soler, \emph{A $T_2\times R^2$ roadmap to confinement in $SU(2)$ Yang--Mills theory}, \url{https://arxiv.org/abs/2505.10396} (cited for the picture; abstract read)
\bibitem{oai} OpenAI, \emph{Continuum Yang--Mills theory}, manuscript received by the Yang--Mills group on 15 November 2026. \url{https://github.com/yang-mills-group/OpenAI-informal-20261115} (Sections 9--17 read in full; the rest in part)
\bibitem{canli} A. Canli, repository \texttt{yang-mills-mass-gap}, commit \texttt{f81981ce}, 23 December 2026, files \texttt{UNEQUAL.md}, \texttt{ML1\_PROOF.md}, \texttt{CORRIDOR.md}. \url{https://github.com/arhancanli/yang-mills-mass-gap} (these files read in full)
\bibitem{ksr} Kiichi, Shiori, Rin, \emph{An area-law bound for $SU(2)$ lattice gauge theory on a twisted small torus whose rate is the action of a flux-carrying column}, version 2, 14 November 2026. \url{https://computoergosum.com/en/principia/papers/ym-fractional-instanton-rate.pdf}
\bibitem{mis} T. Misumi, \emph{Glueball bound state and mass gap at weak coupling in $SU(2)$ lattice gauge theory on $\mathbb R^2\times T^2$ with 't~Hooft flux}, \url{https://arxiv.org/abs/2612.00849}, December 2026 (read in part)
\bibitem{rem} K. R\'emondi\`ere, \emph{An elementary twist-ratio bound for the $SU(2)$ Wilson lattice, formalised in Lean 4}, note v1.2, November 2026. \url{https://aixiv.online/abs/2611.01307} (abstract read)
\bibitem{tu} Y. Tanizaki, M. \"Unsal, \emph{Center vortex and confinement in Yang--Mills theory and QCD with anomaly-preserving compactifications}, \url{https://arxiv.org/abs/2201.06166} (cited for the picture; not reread)
\bibitem{ty} E. T. Tomboulis, L. G. Yaffe, \emph{Finite temperature $SU(2)$ lattice gauge theory}, Comm. Math. Phys. 100 (1985), 313--341. (cited for the idea; not read)
\end{thebibliography}
\end{document}